\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[margin=24mm,top=24mm,bottom=22mm]{geometry}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Disproving Linial's Spanning Tree Conjecture at Minimum Degree Six},pdfauthor={YuWen LI},pdfkeywords={spanning trees, maximum leaf number, connected domination, minimum degree, Lean}}
\definecolor{ink}{HTML}{153849}
\definecolor{sea}{HTML}{006F64}
\definecolor{mist}{HTML}{E7F3F0}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\gc}{\gamma_{\mathrm{c}}}
\newcommand{\sect}[1]{\section*{\large\sffamily\color{ink}#1}}
\tikzset{vert/.style={draw=sea,thick,rounded corners=3pt,fill=white,minimum height=7mm,minimum width=9mm,inner sep=2.4pt},group/.style={vert,fill=mist},conn/.style={draw=ink,semithick}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Disproving Linial's Spanning Tree\\[3pt] Conjecture at Minimum Degree Six\par}
\medskip
\href{https://orcid.org/0009-0001-6507-5965}{YuWen LI}
\quad $\cdot$ \quad 30 December 2026
\end{center}
\begin{abstract}
For each integer $m\ge3$ we construct a connected simple $6$-regular graph on
$37m$ vertices whose maximum number of leaves in a spanning tree is $21m+2$.
The limiting leaf fraction is $21/37=4/7-1/259$, so no fixed additive
constant can restore Linial's proposed bound. To the best of our knowledge,
this is the first counterexample at minimum degree six. Since the bound
holds for minimum degrees three through five, six is the first degree at
which the conjecture fails.
\end{abstract}
\noindent{\small\textbf{MSC 2020}\enspace 05C05, 05C35, 05C69\qquad
\textbf{Keywords}\enspace spanning trees, leaves, connected domination}

\sect{1\quad The bound and the construction}
Let $L(G)$ be the maximum number of leaves in a spanning tree of $G$.
Linial's conjecture \cite[p.~99]{KW} asks whether, for each $k\ge3$, some constant $c_k$
gives $L(G)\ge (k-2)|V(G)|/(k+1)+c_k$ for every connected simple graph of
minimum degree at least $k$. Kleitman and West \cite{KW} proved the bound for
$k=3,4$, and Griggs and Wu \cite{GW} for $k=5$. Luong \cite{Luong} gave
explicit counterexamples for every $k\ge9$, and Li \cite{Li} for $k=8$.
To our knowledge, only $k=7$ now remains open.

A \emph{connected dominating set} is a nonempty set inducing a connected subgraph
such that every vertex outside the set has a neighbour in it.
Write $\gc(G)$ for its minimum size.

\begin{theorem}
For every integer $m\ge3$ there is a connected simple $6$-regular graph
$G_m$ satisfying
\[
 |V(G_m)|=37m,\qquad \gc(G_m)=16m-2,\qquad L(G_m)=21m+2.
\]
\end{theorem}
\noindent
Indeed, $L(G_m)-4|V(G_m)|/7=2-m/7\to-\infty$.
We use the cyclic assembly of \cite[Section~3]{Li} and rooted attachments as in \cite{Luong}.
The key is an eleven-vertex tip whose ports and three triangles force four choices.
Two such tips and their entrances force ten choices per block.

\paragraph{One block.}
Form a clique on $a,b$ and $S=\{s_1,s_2,s_3,s_4\}$.
Join $x$ to all of $S$ and make $x,z_1,z_2$ a triangle.
Join both $z$'s to both members of the independent set $C=\{c_1,c_2\}$.
For each $j\in\{1,2\}$ add an adjacent pair $B_j$ and join both of its
vertices to $z_j,c_1,c_2$. Complete arm $j$ by joining both vertices
of $B_j$ to the two ports $p,q$ of a fresh eleven-vertex tip defined
in Section~2. All vertices in different parts are distinct.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[vert] (a) at (0,.56) {$a$};
\node[vert] (b) at (0,-.56) {$b$};
\node[group] (s) at (1.55,0) {$S$};
\node[vert] (x) at (3,0) {$x$};
\node[vert] (z1) at (4.5,.72) {$z_1$};
\node[vert] (z2) at (4.5,-.72) {$z_2$};
\node[group] (c) at (6.35,0) {$C$};
\node[group] (g1) at (8.25,.72) {$B_1$};
\node[group] (g2) at (8.25,-.72) {$B_2$};
\node[group] (t1) at (10.8,.72) {tip 1};
\node[group] (t2) at (10.8,-.72) {tip 2};
\draw[conn] (a)--(b)--(s)--(a) (s)--(x) (x)--(z1)--(z2)--(x);
\foreach \j in {1,2} {\draw[conn] (z\j)--(g\j)--(c)--(z\j) (g\j)--(t\j);}
\draw[conn,dashed] (a)--++(-1,0) (b)--++(-1,0);
\end{tikzpicture}\par\medskip

\parbox{.96\linewidth}{\small\textbf{Figure 1.} White boxes denote vertices. Shaded boxes denote groups, including
$S$ (a clique of four), $C$ (two independent vertices) and $B_j$ (an edge).
Solid lines denote complete joins except that only $p,q$ connect to $B_j$ in each tip.
Dashed lines go to other blocks.}
\end{center}
\paragraph{Assembly.}
Take $m$ disjoint copies indexed by $0,\ldots,m-1$. Join $b$ in block $i$
to $a$ in block $i+1$ modulo $m$. Add no other edges.
\newpage
\sect{2\quad The tips and the local lower bound}
In each arm write $B_j=\{g_1,g_2\}$, using local names.
The tip consists of the edge $pq$ and three disjoint triangles
$U,V,W$ with vertices indexed by $1,2,3$. Join $p$ to all of $U$
and $q$ to all of $V$. Between $U$ and $V$ put the matching $U_iV_i$.
Join $W_i$ to $U_h$ and $V_h$ exactly when $h\ne i$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[group] (g) at (0,0) {$B_j$};
\node[vert] (p) at (2,.95) {$p$};
\node[vert] (q) at (2,-.95) {$q$};
\node[group] (u) at (5.3,.95) {$U$};
\node[group] (v) at (5.3,-.95) {$V$};
\node[group] (w) at (10,0) {$W$};
\draw[conn] (g)--(p)--(q)--(g);
\draw[conn] (p)--node[above]{all three}(u) (q)--node[below]{all three}(v);
\draw[conn] (u)--node[left]{equal index}(v);
\draw[conn] (u)--node[above,sloped]{unequal indices}(w)
 (v)--node[below,sloped]{unequal indices}(w);
\end{tikzpicture}\par\medskip

\parbox{.96\linewidth}{\small\textbf{Figure 2.} Each $g_i$ sees both $p$ and $q$.
The three pairs of triangles contribute $3$, $6$ and $6$ edges between them.}
\end{center}

Each arm has $2+11=13$ vertices, so each block has
$6+5+2\cdot13=37$. The graph is simple and connected.
The following counts include the edges between blocks.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
Vertex & Neighbours by group & Degree\\
\midrule
$a,b$ & Other clique vertices, one vertex in the adjacent block & $5+1$\\
$s_i$ & Other clique vertices, $x$ & $5+1$\\
$x$ & $S$, both $z$'s & $4+2$\\
$z_j$ & $x$, the other $z$, $C$, $B_j$ & $1+1+2+2$\\
$c_i$ & Both $z$'s, $B_1\cup B_2$ & $2+4$\\
$g_1,g_2$ & The other entrance, $\{z_j,c_1,c_2\}$, both ports & $1+3+2$\\
$p,q$ & The other port, $B_j$, the corresponding triangle & $1+2+3$\\
$U_i,V_i$ & Own triangle, matching partner, port, two vertices of $W$ & $2+1+1+2$\\
$W_i$ & Own triangle, two vertices of $U$, two of $V$ & $2+2+2$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\begin{lemma}
Every connected dominating set $D$ contains at least four vertices of
each tip and at least one vertex of the corresponding pair $B_j$.
\end{lemma}
\begin{proof}
No vertex of $U\cup V\cup W$ has a neighbour outside its tip.
To dominate $W_1$, the set $D$ must therefore meet each tip.
From any vertex of $D$ in a tip, take a path in $G_m[D]$ to a vertex of $D$
in another tip. It must leave the first tip through $p$ or $q$ and then pass
through $B_j$. Hence every component of the selected vertices in the tip
contains a port. Suppose at most three vertices of the tip are selected.

\emph{Both ports are selected.}
To dominate $W$, one more vertex is necessary.
It must touch a port to connect to the rest of $D$, so it is $U_i$ or
$V_i$ for some $i$. Either choice leaves $W_i$ undominated.

\emph{Only one port is selected.}
By symmetry take it to be $p$. To reach a vertex dominating $W$,
a path from $p$ inside the selected tip must use some $U_i$.
Let $h,\ell$ be the other two indices in $\{1,2,3\}$. The pair $p,U_i$ leaves
$V_h,V_\ell,W_i$ undominated. The last vertex must touch $p$ or $U_i$.
A second vertex of $U$ sees only one vertex of $V$.
The only available vertex of $V$ is $V_i$, which misses $W_i$.
Finally, $W_h$ misses $V_h$ and $W_\ell$ misses $V_\ell$.
These are all the possibilities.
\end{proof}

\newpage
\sect{3\quad Exact counts}
\begin{proof}[Proof of Theorem 1]
Fix a connected dominating set $D$. We count its vertices in three
disjoint parts. We do not assume that the part of $D$ in a single
block is connected.

\emph{Inside a block, away from the clique.}
Let $H$ consist of the $31$ vertices outside the six-vertex clique of
this block. The two arms contribute at least ten vertices by Lemma~2.
Only $x$ has a neighbour outside $H$, so $x\in D$.
A selected path from an arm to $x$ must use $z_1$ or $z_2$.
If only one vertex among $z_1,z_2,c_1,c_2$ belonged to $D$, it would be
some $z_j$, leaving the other arm with no exit in $G_m[D]$.
Consequently $|D\cap H|\ge 10+1+2=13$.

\emph{Inside the clique.}
Every selected path leaving $H$ must meet $S$, giving one further vertex
per block. This leaves only $a,b$ uncounted in each block.

\emph{Between blocks.}
Project paths in $G_m[D]$ to the block indices. Since $D$ meets every
block, the edges between blocks having both endpoints in $D$ connect all
$m$ indices. Choose $m-1$ of these edges. Their $2(m-1)$ endpoints
are distinct and belong to the uncounted pairs $\{a,b\}$. Counting them gives
\[
 |D|\ge13m+m+2(m-1)=16m-2.
\]

\emph{Attainment.}
In each block select $s_1,x,z_1,z_2$ and, in each arm,
$g_1,p,q,U_1,U_2$. These fourteen vertices induce a connected
subgraph and dominate the block. In particular every $W_i$ sees
$U_1$ or $U_2$. Add both endpoints of the $m-1$ edges linking
consecutive blocks along the path $0,1,\ldots,m-1$. Each endpoint
sees the selected $s_1$ in its block. This gives a connected
dominating set of size $16m-2$.

The nonleaves of any tree of order at least three form a connected dominating
set, so $L(G_m)\le37m-\gc(G_m)$. Conversely, take a tree spanning a minimum
connected dominating set and attach each remaining vertex by one edge.
All attached vertices are leaves, giving $L(G_m)\ge37m-\gc(G_m)$.
Thus $L(G_m)=37m-\gc(G_m)=21m+2$.
\end{proof}

\noindent\textbf{Sharpness and scope.}
The limiting domination fraction $16/37$ exceeds $3/7$ by exactly $1/259$.
Since $4|V(G_m)|-7L(G_m)=m-14$, the first strict violation of $L\ge4n/7$
in this family occurs at $m=15$ ($555$ vertices, $317$ leaves).
We do not claim global minimality.
Simarova's lower bound \cite{Sim} and Theorem~1 place the best asymptotic
leaf fraction for minimum degree at least six in $[11/21,21/37]$.
Whether $21/37$ is optimal remains open.

\medskip
{\small\noindent\textbf{Verification and contributions.}
YuWen LI selected the problem and directed the research and verification. OpenAI's ChatGPT and Codex assisted by generating the construction, mathematical arguments, manuscript, Lean proofs and verification scripts.
The \href{https://github.com/StarwardDust/linial-degree-six/releases/tag/v1.0.0}{Lean 4.19.0 release (v1.0.0)}
reuses eleven general modules from \cite{Li}.
The new modules FamilySix, Specification and Linial6
certify the block, check its adjacency rules and prove the exact counts and
unbounded deficit. The proof above is self-contained.\par}
\begingroup
\small
\renewcommand{\refname}{\normalsize\sffamily\color{ink}References}

\endgroup
\end{document}